\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\area}{\operatorname{area}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Z}{\mathbb Z}

\title{A missing value in the convex-hull area spectrum of polyhexes}
\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{15 December 2026}
\begin{document}

\begin{abstract}
For a polyhex with $n$ cells, measured in units of one cell, the largest convex-hull area is $M(n)=\lceil n^2+14n/3\rceil/6$. We prove that $M(n)-1/6$ cannot occur when $n\equiv2\pmod3$. The proof combines the tree-area and width bounds with lattice-area integrality. This gives an infinite family of missing values immediately below the maximum. We also obtain a necessary condition on every spanning tree of a polyhex whose hull area is within $1/6$ of the maximum.
\end{abstract}
\maketitle
\section{Introduction}
The maximum of a finite area spectrum describes its endpoint, but says little about the values immediately below it. For polyhexes, the areas lie on a lattice with spacing $1/6$ when a cell has area one. It is therefore natural to ask whether every lattice value between the minimum and maximum occurs. The answer is already negative at the first value below the maximum for one residue class of the number of cells.

Gaur~\cite{gaur} determined the maximum hull area and proved uniqueness of the maximizing arrangement. The monograph's manuscript~\cite{source} asks the finer spectrum question. The result here excludes the value $M(n)-1/6$ for every $n\equiv2\pmod3$. Uniqueness of the maximum alone does not imply such an exclusion: it must also be shown that no nonmaximizing arrangement has the next possible area.

The proof separates two sources of loss. A spanning tree may distribute its edges unevenly among the three lattice directions. Even with balanced direction counts, the centre hull and the sum of its widths may fail to attain their respective bounds. The first loss is either zero or at least three units of six times the area. The remaining losses have weights three and two. None of these losses can sum to one.

\section{Coordinates and area decomposition}
A polyhex is the union of finitely many cells of a fixed regular hexagonal tiling, with connected edge-adjacency graph. We identify the lattice of cell centres with $\Z^2$ in an axial basis. The affine change of coordinates is chosen so that a fundamental lattice parallelogram and a hexagonal cell both have area one. Euclidean angles are not measured using the coordinate dot product in this representation, but determinants and areas are measured in these normalized coordinates.

The cell centred at the origin is
\[
H=\conv\{(2,-1),(1,1),(-1,2),(-2,1),(-1,-1),(1,-2)\}/3.
\]
For a compact set $K$ and a linear functional $f$, write
$w_f(K)=\max_K f-\min_K f$.
The width of a point is zero, so these definitions also cover degenerate centre hulls.

\begin{lemma}[Adding a segment]\label{segment}
For a nonempty compact convex planar set $K$ and a vector $v$,
\[
\area(K+[0,v])=\area(K)+w_{\det(v,\cdot)}(K).
\]
\end{lemma}
\begin{proof}
The assertion is immediate for $v=0$. Otherwise apply a determinant-one linear change of coordinates taking $v$ to $(1,0)$. Each nonempty horizontal section of the transformed set is a closed interval, possibly a point. Adding the horizontal unit segment increases its length by one. The set of heights with a nonempty section is the projection interval of $K$. Integrating the section lengths gives the formula, including when $K$ is a segment or point. The length of the projection interval in these coordinates is the stated determinant width.
\end{proof}

\begin{lemma}[Hexagonal parallel body]\label{parallel}
For every nonempty compact convex set $K$,
\[
\area(K+H)=\area(K)+1+
\frac{w_{q+2r}(K)+w_{q-r}(K)+w_{2q+r}(K)}3.
\]
\end{lemma}
\begin{proof}
Up to translation, $H$ is the sum of the segments with vectors
\[
v_1=(1,1)/3,\qquad v_2=(-1,2)/3,\qquad v_3=(-2,1)/3.
\]
Apply Lemma~\ref{segment} three times. Width is additive under Minkowski addition, and the width of $[0,v_j]$ for the functional $\det(v_i,\cdot)$ is $|\det(v_i,v_j)|$. Consequently the area increment is
\[
\sum_i w_{\det(v_i,\cdot)}(K)+\sum_{i<j}|\det(v_i,v_j)|.
\]
The three determinants in the second sum have absolute value $1/3$. The three functionals in the first sum are, up to sign, $(q-r)/3$, $(2q+r)/3$ and $(q+2r)/3$. This proves the identity.
\end{proof}

\section{Spanning-tree bounds}
For the centre set $C$, put $A=\area(\conv C)$ and let $W$ be the sum of the widths of $\conv C$ under $q+2r,q-r,2q+r$. These widths are integers. The zonotope expression for the cell gives
\begin{equation}\label{area}6\area(\conv P)=6A+6+2W.\end{equation}
A spanning tree has $s=n-1$ edges. If its unoriented direction counts are $a,b,c$ and $m=\max(a,b,c)$, the tree determinant bound and the width bound give
\begin{equation}\label{bounds}2A\le Q:=ab+bc+ca,\qquad W\le 3s+m.\end{equation}
These statements, including the width bound, are proved in \cite[II.7]{source}. The tree inequality also follows from \cite[Theorem 1.4]{gori}. We use these geometric results as established inputs. Since $C\subset\Z^2$, the shoelace formula implies $2A\in\Z$, including degenerate centre hulls.
\begin{theorem}
Let $n=3t+2$, where $t$ is a nonnegative integer. No polyhex with $n$ cells has convex-hull area $M(n)-1/6$.
\end{theorem}
\section{The arithmetic gap}
Define
\[L(a,b,c)=3(ab+bc+ca)+6+6s+2m,\qquad N=9t^2+26t+14.\]
For $s=3t+1$, the balanced triple is a permutation of $(t,t,t+1)$ and its score is $N=6M(n)$.
\begin{lemma}\label{gap}
If $a,b,c$ are nonnegative integers of sum $3t+1$, then either they are a permutation of $(t,t,t+1)$ or $L(a,b,c)\le N-3$.
\end{lemma}
\begin{proof}
Sort $a\le b\le c$. If $c-a\ge2$, replace $(a,b,c)$ by $(a+1,b,c-1)$ and sort again. The change in $Q$ is $c-a-1$. If $c=b$, the maximum stays unchanged and $L$ increases by at least $3$. If $c>b$, the maximum decreases by one and $L$ increases by $3(c-a-1)-2$. In this second case $c-a=2$ would give $b=a$ or $b=a+1$, so $s$ would be $3a+2$ or $3a+3$, contrary to $s\equiv1\pmod3$. Thus the increase in this case is at least $4$. Balancing terminates, for example because the sum of squares strictly decreases at each step. An initially unbalanced triple therefore has score at least three below the balanced score.
\end{proof}
\begin{proof}[Proof of the theorem]
The integers $u=Q-2A$ and $v=3s+m-W$ are nonnegative by \eqref{bounds}. Equation \eqref{area} becomes
\[6\area(\conv P)=L(a,b,c)-3u-2v.\]
If its left side were $N-1$, Lemma~\ref{gap} would force the counts to be balanced. Then $L=N$ and $3u+2v=1$, which is impossible for nonnegative integers $u,v$.
\end{proof}
\section{Consequences and examples}
The first instances illustrate the location of the excluded value:
\[
\begin{array}{c|rrrrr}
n&2&5&8&11&14\\ \hline
6M(n)&14&49&102&173&262\\
6M(n)-1&13&48&101&172&261
\end{array}
\]
For $n=2$ all polyhexes are congruent and the exclusion is immediate. The same argument works uniformly for this case and every larger value in the residue class.

\begin{proposition}[Near-maximum direction counts]
If a polyhex with $3t+2$ cells has hull area at least $M(3t+2)-1/6$, then every spanning tree of its adjacency graph has direction counts which are a permutation of $(t,t,t+1)$.
\end{proposition}
\begin{proof}
Choose any spanning tree. Equations~\eqref{area} and~\eqref{bounds} give
\[6\area(\conv P)\le L.\]
Thus $L\ge N-1$, and Lemma~\ref{gap} forces the stated counts. The tree was arbitrary, so the conclusion holds for every spanning tree.
\end{proof}

The conclusion concerns the distribution of tree edges, not a classification of the cells. In particular it does not show that every balanced tree attains the maximum, nor does it construct arrangements at all other lattice values. Establishing those existence statements requires additional geometric constructions.

\section{Formal verification}
{\raggedright
The main theorem is formalized as \texttt{missing\_one\_polyhex} in \texttt{Item10GapGeometry.lean}. Its hypotheses are the geometric polyhex predicate and the cell-count equation $|S|=3t+2$. Its conclusion excludes the stated Lebesgue measure of the convex hull of the cell union. No area decomposition is assumed in the statement.

The geometric proof proceeds through \texttt{ExactSlicing.lean} and \texttt{ExactArea.lean}. The first proves exact segment addition by integrating compact interval slices, then transports the identity to arbitrary directions. The second applies it to the three-segment decomposition of the hexagon and proves the centre-hull/width identity. Lattice hull integrality is supplied by \texttt{volume\_hull\_lattice}. The resulting integer deficit is excluded by the arithmetic theorem in \texttt{Item10Gap.lean}.

The near-maximum direction-count condition is also formalized for every growth tree. All these declarations use only the standard Lean axioms. The full polyhex spectrum conjecture includes existence assertions for the other values, which are not proved by this exclusion theorem.
\par}

\end{document}